\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathpazo}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{microtype,booktabs,array,tabularx,ragged2e,enumitem}
\usepackage{xcolor,titlesec,fancyhdr,needspace}
\definecolor{ink}{HTML}{19374B}
\definecolor{sea}{HTML}{006362}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Recovering Mathematical Structure from Partial Information},pdfauthor={Etsuo Kato},pdfsubject={Relative quantities, iteration, rigidity, and statistical identification}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesubsection}}{.65em}{}
\titlespacing*{\section}{0pt}{14pt plus 3pt}{6pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt}{4pt}
\setlist[enumerate]{leftmargin=1.75em,itemsep=3pt,parsep=0pt,topsep=4pt}
\newcolumntype{L}[1]{>{\RaggedRight\arraybackslash}p{#1\linewidth}}
\newcolumntype{Y}{>{\RaggedRight\arraybackslash}X}
\newcolumntype{R}{>{\raggedleft\arraybackslash}X}
\begin{document}
\thispagestyle{plain}
{\color{sea}\hrule height 1.2pt}
\vspace{12pt}
{\fontsize{23}{27}\selectfont\bfseries\color{ink}Recovering Mathematical Structure\\from Partial Information\par}
{\large\itshape Relative quantities, iteration, rigidity, and statistical identification\par}
\vspace{4pt}
\textbf{Etsuo Kato}\quad{\small\href{https://orcid.org/0009-0009-4172-0817}{ORCID 0009-0009-4172-0817}}\hfill 2 January 2027
\par\vspace{4pt}
{\color{ink}\hrule}
\begin{small}
\medskip
\textbf{\textcolor{sea}{Abstract.}} What remains of an operation when we retain only comparisons between its outputs? This question leads from subtraction and ratios to an apparent paradox about continuous iteration. Two analytic height functions can recover ordinary arithmetic in the presence of addition. Their change of coordinates alone can interpret a real exponential field while failing to define multiplication of the original time variables. We explain the difference by tracking the domain on which each operation acts. We then study three further restrictions on recovery. For a convergent analytic orbit, the transcendence degree of the iterate field gives the minimum semialgebraic state dimension over the reals. Even a long finite Taylor expansion can leave that dimension undetermined. A statistical identification theorem must separate what the data say about a cost from what they say about a reward. A finite observation scheme must specify which samples can be moved, lost or reweighted. For a sinusoid with a polynomial trend of degree at most $m$, one known erasure raises the required window length from $m+5$ to $10+2\lfloor m/2\rfloor$. Across thirty-four papers we compare the mechanisms that make these distinctions visible, give elementary proofs of several connecting facts, and formulate questions about the information needed to pass from one form of recovery to another.

\end{small}

\Needspace{8\baselineskip}
\section{The first question}

Subtraction, division and logarithms answer three versions of the same question. Starting at $b$, which parameter takes us to $a$?

\par\smallskip\noindent\begin{minipage}{\linewidth}\small
\begin{tabularx}{\linewidth}{@{}L{.56}Y@{}}\toprule
\textbf{\color{ink}Action on the reference value} & \textbf{\color{ink}Parameter}\\ \midrule
{$b+t=a$} & {$a-b$}\\ \addlinespace[2pt]
{$bt=a$} & {$a/b$}\\ \addlinespace[2pt]
{$b^t=a$} & {$\log_b a$}\\ \addlinespace[2pt]
\bottomrule\end{tabularx}\end{minipage}\par\smallskip

Use positive arguments in the last two rows and exclude base one in the last. A fourth row is available when a strictly increasing continuous iteration $T_b$ has been chosen. The equation $T_b(t)=a$ gives a height $A_b(a)$. At integer heights the values are prescribed by a recurrence. Between them the choice of height requires justification.

There are two ways to forget information in this table. We may erase the labels on the parameter column and keep only the coincidence of two answers. Or we may keep the answers as elements of the original domain and allow them to enter new questions. The difference is already visible for subtraction. Knowing that $x-y=z-w$ lets us complete parallelograms. Choosing an origin turns this operation into addition. If subtraction itself is available, the origin is the answer to any diagonal query.

This distinction governs the organization of this survey. Sections 2–5 ask what can be defined or uniquely selected from iteration data. Section 6 asks which operations can generate an observed orbit. Sections 7–9 study measurements through optimization, survival under deletion, and sampling. Section 10 compares the results and formulates further questions.

This survey compares the author's 34 Hexagon preprints \cite{kato1}–\cite{kato34}. The numbers are stable reference labels, independent of publication order. The reading guide groups them by question. We compare what counts as recovery in each experiment without assuming a common reconstruction theorem. We report results under the hypotheses of the cited papers and give short arguments for selected connections. We have not independently reverified the proofs of all 34 papers or assessed priority across the surrounding literature. Lettered references give context outside the surveyed collection.

\Needspace{8\baselineskip}
\section{What a reconstruction statement promises}

\Needspace{5\baselineskip}
\subsection{A test for identifiability}

Let $D:X\to Y$ record observations, and let $Q:X\to Z$ be the quantity of interest. The weakest exact question asks whether there is a function $R:D(X)\to Z$ with $Q=R\circ D$.

\textbf{Proposition~2.1.} Such an $R$ exists precisely when $D(x)=D(x')$ implies $Q(x)=Q(x')$. If $Y,Z$ carry metrics, the least Lipschitz constant of a recovery on $D(X)$, assuming the implication, is
\[
\sup_{D(x)\ne D(x')}
\frac{d_Z(Q(x),Q(x'))}{d_Y(D(x),D(x'))},
\]
where the empty supremum is zero and infinity is allowed.

\textbf{Proof.} Each nonempty fiber specifies a unique output by the implication. Every pair of distinct observations occurs in the displayed supremum, and every term there is a pairwise Lipschitz constraint.~$\square$

The two clauses have different empirical consequences. Arbitrarily close observations with widely separated targets can coexist with exact identification. Conversely, a design that keeps the diameter of $Q(D^{-1}(y))$ for every observed $y$ below a tolerance can be useful even when exact recovery fails.

\Needspace{5\baselineskip}
\subsection{Four additional requirements}

A first-order definition of multiplication must give a formula for the ternary relation $xy=z$ in the specified structure. Parameter-free recovery prohibits naming additional points. Uniformity asks for the same formula as the data vary. A formula itself is finite, even if the language names infinitely many maps.

An interpretation may instead present a field on a definable set of tuples modulo a definable equivalence relation. The mathematical assertion that this field is isomorphic to the real field supplies no formula transporting its operations to a particular external copy of the line.

A realization asks for a finite state, an update and a readout in a designated class of operations. Existence allows hidden state. It need not supply a uniform algorithm that constructs this state from a given observation.

A characterization by optimization prescribes the behavior of a minimizer as the input varies. The data may be unchanged by adding a constant to the objective or multiplying it by a positive constant. Uniqueness must therefore specify its normalization.

The common starting point is a comparison of indistinguishable inputs. Each extra requirement changes which witnesses count as solutions.

\Needspace{5\baselineskip}
\subsection{From differences to a coordinate}

Suppose $A$ is a bijection from a set $S$ to an open interval $J$. Write
\[
D_A(x,y,z,w)\ \Longleftrightarrow\ A(x)-A(y)=A(z)-A(w).
\]
\textbf{Lemma~2.2.} If $B:S\to\mathbb R$ also gives the same relation and $B\circ A^{-1}$ is continuous, then $B=aA+b$ with $a\ne0$.

\textbf{Proof.} For $u,v\in J$, the midpoint $m$ satisfies $m-u=v-m$. The relation carries this equality to the images under $B\circ A^{-1}$. Iterating gives affine interpolation at dyadic fractions of each segment. Continuity gives every fraction. The affine functions on overlapping nondegenerate segments agree, and the equality relation rules out a constant.~$\square$

The hypothesis on regularity matters. On the full real line an additive bijection preserves the relation even if it is discontinuous. Also, a known unit step fixes the slope of an affine ambiguity but leaves the origin undetermined. These elementary observations help explain the strength of the two-coordinate rigidity theorem in \cite{kato22}.

\Needspace{8\baselineskip}
\section{Ratios, named maps and a variable base}

\Needspace{5\baselineskip}
\subsection{Reusing the answer}

For a toy model take $R(x,y)=x/y$ on the positive half-line. The diagonal defines $1$. The graph of a product is given by $R(z,y)=x$. This recovers multiplication, yet the transformation $x\mapsto x^c$ for $c>0$ preserves every ratio query. For $c\ne1$ it fails to preserve addition since it fixes $1$ and moves $2$. Thus ordinary addition admits no parameter-free definition from this ratio graph alone.

For an increasing homeomorphism $h:(1,\infty)\to(0,\infty)$, write $H_a(b)=h(b)/h(a)$. The lower endpoint test of \cite{kato25} asks whether both limits
\[
d_2=\lim_{a\downarrow1}H_a(a^2),\qquad d_3=\lim_{a\downarrow1}H_a(a^3)
\]
exist in $(0,\infty)$ with $d_2>1$. When they do, transport multiplication through $H_a$ and let $a\downarrow1$. The resulting operation is $(x^\alpha+y^\alpha)^{1/\alpha}$, with $d_n=n^{1/\alpha}$ for $n=2,3$. The two scales suffice because $\lbrace 2^i3^j:i,j\in\mathbb Z\rbrace$ is dense in the positive reals and monotonicity extends the limiting scaling law from this subgroup. The upper endpoint test replaces $a\downarrow1$ by $a\to\infty$ \cite[Theorem 4]{kato25}. In the oscillating example of \cite{kato25} the square ratio tends to two but the cube ratio fails to converge at either endpoint. Yet the log-periodic tables studied there admit a uniform parameter-free construction of ordinary addition, exponentiation and the positive integers. A failed limit test rules out that procedure alone.

\Needspace{5\baselineskip}
\subsection{Three experiments with tetration}

Put $\eta=e^{1/e}$ and let $T_b$ denote the normalized real Kneser tetration for $b>\eta$, with $T_b(0)=1$ and $T_b(t+1)=b^{T_b(t)}$ on its appropriate domain. These formulas describe the objects externally. In a reduct the symbols $e$, exponentiation and even order need not be available.

\par\smallskip\noindent\begin{minipage}{\linewidth}\small
\begin{tabularx}{\linewidth}{@{}L{.40}Y@{}}\toprule
\textbf{\color{ink}Data made available} & \textbf{\color{ink}Reported outcome}\\ \midrule
{A ternary graph with the base as an argument} & {Parameter-free real arithmetic \cite[Theorem F]{kato1} and positive integers \cite[Theorem B]{kato5}}\\ \addlinespace[2pt]
{A separate graph predicate for each fixed base, in the pure named-graph setting} & {No infinite definable linear order \cite{kato23}, and even unary enrichment does not yield successor \cite{kato24}}\\ \addlinespace[2pt]
{Ordinary addition and two distinct analytic tetrations with positive derivative} & {Order, ordinary multiplication and the integers \cite{kato5}}\\ \addlinespace[2pt]
\bottomrule\end{tabularx}\end{minipage}\par\smallskip

The first language permits a variable to occur first as a height or value and later as a base. The second permits a formula to use only finitely many fixed labels. The third allows sums of independently observed quantities. Consequently the last two rows make compatible claims about the same maps.

The reduction in \cite{kato23} is especially useful. In the named-graph setting the successor problem reduces to a finite word in maps and partial inverses agreeing with successor on the positive half-line. A lower bound of fourteen letters even on a tail leaves the possibility of a long word. Paper \cite[Corollary~1.2]{kato24} combines free generation with the recurrence to rule out every such word. Suppose $w$ represents translation by one as a germ. The one-base case is excluded by growth. For two bases $b<c$ in the word, put $A_b=T_b^{-1}$ and similarly for $c$. Then $T_bwA_b(x)=b^x$ and
\[
M=(T_bwA_b)^{-1}(T_cwA_c),\qquad M(x)=(\log_b c)x.
\]
Thus $MwM^{-1}$ translates by $\log_b c>1$ and commutes with $w$. By freeness the words commute in the free group. A commuting conjugate of a nontrivial element there must equal that element or its inverse, contradicting the translation length.

An o-minimal structure has only finite unions of points and intervals as definable unary sets. Rolin, Speissegger and Wilkie \cite{RSW} observed that two individually o-minimal expansions can together define the integers. Using the differential equation of \cite{RSS}, paper \cite{kato8} constructs a continuum of real analytic examples over the ordered additive group. The same parameter-free formula works for every distinct pair.

For the distinct problem of defining the integers in a real field expanded by a closed discrete set, see \cite{Hi}.

\Needspace{5\baselineskip}
\subsection{Comparing two difference relations}

For two distinct bases above $\eta$, \cite{kato22} works with equalities of Abel differences. In the setting on $(1,\infty)$, a nonconstant map preserving both relations into the corresponding pair for two target bases above $\eta$ must fix the base labels and every point. Only forward preservation is required. Each true equality of differences must remain true after mapping its four arguments, separately for each base. The point map need not be assumed continuous or bijective. A right-ray result for bases above one yields identity on a tail under the paper's hypotheses.

This is stronger than applying Lemma~2.2 twice. The two affine freedoms must arise from one map of the underlying points. It is also a different claim from a formula computing that map from arbitrary input data. A rigidity result can remove competing maps without furnishing a first-order construction.

\Needspace{8\baselineskip}
\section{How much of a continuous iteration is forced?}

\Needspace{5\baselineskip}
\subsection{The freedom between integers}

An Abel coordinate for $f$ satisfies $A(f(x))=A(x)+1$. If $h(t+1)=h(t)+1$, then $h\circ A$ is another coordinate whenever the ranges match. For instance,
\[
h(t)=t+\varepsilon\sin(2\pi t),\qquad 2\pi|\varepsilon|<1
\]
is increasing, real analytic and fixes every integer. It changes fractional heights while preserving integer observations. Thus even a real analytic interpolation problem needs a selection principle.

The Kneser construction \cite{Kn} studied in \cite{kato1} supplies such a principle through its analytic normalization. Under \cite[Theorem A]{kato1}, injectivity on the initial region including its two open sides gives uniqueness of the Abel coordinate up to an additive constant. Monotonicity on the real line alone leaves the periodic freedom above. The results identify the normalized branch, give joint real analyticity in the relevant variables and control derivatives. These conclusions have distinct uses. Parameter dependence supports comparisons across bases. Height derivative bounds can remove possibilities left open by the integer recurrence.

\Needspace{5\baselineskip}
\subsection{The same factor in several vector fields}

For a smooth interpolation satisfying $K(x,t+1)=x^{K(x,t)}$ on an interval of bases above one, set $T_n(x)=K(x,n)$ and $h_n(x)=\partial_t K(x,n)$, with $T_1(x)=x$ and $v=h_1$ nowhere zero on the interval under consideration. The infinitesimal change in the \textbf{base} in \cite{kato2} comes from differentiating $T_n^{-1}\circ K(\cdot,n+\varepsilon)$ at $\varepsilon=0$. Thus the coefficient of the field includes the derivative of the inverse. Here $T_n'>0$ follows by induction from $T_1'=1$ and $T_{n+1}'=T_{n+1}(T_n/x+T_n'\log x)$.
\[
h_{n+1}=T_{n+1}\log(x)\,h_n,\qquad
u_n=\frac{h_n}{T_n'}=v w_n,\qquad w_1=1.
\]
The tower determines the functions $w_n$. It leaves a common factor $v$. For the associated fields $X_n=u_n\partial_x$,
\[
[X_i,X_j]=v^2(w_iw_j'-w_jw_i')\partial_x.
\]
The two terms involving $v'$ cancel. Write $W=w_iw_j'-w_jw_i'$. Since $W=w_i^2(w_j/w_i)'$, positivity of $w_i$ and the nonvanishing ratio derivative in \cite[Lemma~3.1]{kato2} give $W\ne0$ throughout the interval. The space in the criterion of \cite{kato2} can be written as
\[
\mathcal E_{ij}=\frac{1}{W^2}\operatorname{span}_{\mathbb R}\lbrace w_i^2,w_iw_j,w_j^2\rbrace.
\]
Indeed, in a coordinate $s$ with $\partial_s=X_i$, put $h=w_j/w_i$. Then $dh/ds=vW/w_i$. The condition that $(dh/ds)^2$ be a polynomial of degree at most two in $h$ is precisely $v^2\in\mathcal E_{ij}$.

For the interpolation class of \cite{kato2}, an exceptional pair generates a finite-dimensional Lie algebra. Its occurrence is equivalent to membership of $v^2$ in a particular three-dimensional space associated with the pair. Distinct spaces have zero intersection, so at most one pair is exceptional. Any three distinct positive integer heights therefore generate an infinite-dimensional algebra. The growth test and its application to Kneser tetration in \cite[Theorems 4–5]{kato2} go further. \textbf{Every pair of distinct positive integer heights in the Kneser case generates an infinite-dimensional Lie algebra.}

The distinction between two spaces and a whole family deserves emphasis. Three distinct lines in a plane intersect pairwise only at zero, yet their sum cannot be direct. Paper \mbox{\cite[Theorem~B]{kato4}} proves the direct sum assertion even for polynomials of unrestricted degree in the pair variable $z_{ij}=1-w_j/w_i$, with all positive integer denominator exponents considered together. For rational functions of that variable there are nontrivial relations, but only the pairs $(1,2)$ and $(2,3)$ participate. Allowing algebraic coefficient germs adds no further relations \cite[Theorem A]{kato4}.

\Needspace{5\baselineskip}
\subsection{A probabilistic selection principle}

The Bayesian experiment in \cite{kato3} asks when a common signal can update forecasts within a location-scale family while preserving the original laws on average. For a single forecast and strictly positive $C^1$ densities, the possibility of arbitrarily small nontrivial updates at every state selects Gaussian and full-line Pearson IV or VII laws up to the specified affine changes. With simultaneous updates and a $C^2$ parameter map having continuous real non-affine boundary values on an interval, the family is Cauchy. In quartile coordinates the parameter map is holomorphic or antiholomorphic.

The geometry is visible in the density
\[
p_{a,b}(x)=\frac{1}{\pi}\frac{b}{(x-a)^2+b^2},\qquad b>0.
\]
Its two parameters form a point $a+ib$ in the upper half-plane, a parametrization also used by McCullagh \cite{Mc} in studying Möbius transformations. The principal logarithm approaches $\log|x|$ on the positive boundary and $\log|x|+i\pi$ on the negative boundary. The change of imaginary part accounts for the scale $\pi$ in the preserving kernel of \cite{kato3}. The paper also relates the endpoint density of a phase law to a height derivative. The probabilistic conditions select a family and a map, while \cite{kato2} uses a derivative to rule out finite-dimensional behavior. The shared coordinate permits this comparison without identifying the two selection problems.

\Needspace{8\baselineskip}
\section{The change of coordinates problem}

\Needspace{5\baselineskip}
\subsection{Which line carries the field?}

Let $E_r(x)=e^x-r$. Fix $p\ne q$ and a common invariant right ray $I=(c,\infty)$. In the analytic theorem \cite{kato30}, $A,B$ are analytic near $[c,\infty)$, have positive derivatives on $I$, and satisfy
\[
A(E_p(x))=A(x)+1,\qquad B(E_q(x))=B(x)+1.
\]
Put $X=B^{-1}$ and $H=A\circ X$ on $B(I)$. We name only the graph of this partial transition in $\mathcal M=(\mathbb R,<,+,H)$. Here and below definability allows real parameters unless specified otherwise.

The inverse $X$ is a useful device in the proof. It is not an input to $\mathcal M$. Forgetting this point would make it hard to explain why the result about two named tetrations in Section 3 does not settle the problem.

Three conclusions should be read together.

\begin{enumerate}
\item For the unequal-parameter $C^2$ setting with positive derivatives, \cite{kato11} gives a uniform parameter-free definition of the unit $1$ on the time line.
\item Under the hypotheses of \cite{kato15} one can interpret a real exponential field and obtain the ordered pair of exponential parameters by limits in that field.
\item Under the common-ray analytic hypotheses above, \cite{kato30} excludes ordinary multiplication on the original time line, even with substantial extra predicates. This answers negatively the question left open in \cite{kato11} and \cite{kato15} for these analytic pairs.
\end{enumerate}

The word \emph{original} does mathematical work. A definable identification respecting the appropriate coordinates would convert an interpreted multiplication into the required ternary relation. The negative theorem rules out exactly such a conversion.

\par\smallskip\noindent\begin{minipage}{\linewidth}\small
\begin{tabularx}{\linewidth}{@{}L{.32}Y@{}}\toprule
\textbf{\color{ink}Input to the argument} & \textbf{\color{ink}Role in \cite{kato30}}\\ \midrule
{\cite[Theorem~6.6]{kato5} and \cite{kato11}} & {Nonconstant periodic drift and recovery of the integer predicate in the original structure}\\ \addlinespace[2pt]
{\cite{kato28} and \cite{kato29}} & {Smooth conjugacy and control of bounded Abel shifts for the construction in \cite[Sections 2–3]{kato30}}\\ \addlinespace[2pt]
{\cite[Theorem~1.1]{kato30}} & {Uniform finite rank of unary boundaries in an expansion already naming all integer relations}\\ \addlinespace[2pt]
\bottomrule\end{tabularx}\end{minipage}\par\smallskip

The first row explains what is present before enrichment. Corollary~5.2 below uses only the last row once the integer predicate is supplied.

\Needspace{5\baselineskip}
\subsection{Why a periodic limit is informative}

Write $D(t)=H(t)-t$. For $x=X(t)$ one has
\[
D(t+1)-D(t)=A(E_q(x))-A(E_p(x)).
\]
The arguments on the right have fixed difference $p-q$ and grow rapidly. Derivative estimates turn this identity into control of consecutive profiles. The following elementary observation separates the summation step from the difficult estimates.

\textbf{Lemma~5.1.} Let $D$ be continuous on a tail. If for some integer $N$
\[
\sum_{n\ge N}\;\sup_{0\le u\le1}|D(n+1+u)-D(n+u)|<\infty,
\]
then $D(n+u)$ converges uniformly on $[0,1]$ to the restriction of a continuous one-periodic function.

\textbf{Proof.} The tail sum bounds every difference between later profiles in supremum norm. The limit is continuous. The value at the right endpoint is also the limit along the left endpoints with the index advanced by one.~$\square$

The lemma alone allows a constant limit. For mixed-base tetration, Justus \cite{Ju} formulated convergence as a phase law. Paper \cite{kato5} credits the research note \cite{TKG} with the argument for nowhere real analyticity in the Kneser case. See also Paulsen and Cowgill \cite{PC} on incompatible growth. Paper \cite[Theorem~6.6]{kato5} treats Abel coordinates on half-lines and \cite[Theorem B]{kato5} applies the drift analysis to integer definability. For the coordinates covered by \cite[Theorem~8.3]{CKP}, a finite limit of $A(x)-B(x)$ would force equal parameters, giving another route to nonconstancy.

A continuous nonconstant periodic function has a closed proper period subgroup containing a nonzero element. It is therefore a lattice. Indeed, arbitrarily small positive periods would make the group dense, and a positive infimum is attained by closure. Division with remainder then gives the lattice description. Detecting a lattice, fixing its unit and multiplying arbitrary real times are three different tasks.

\Needspace{5\baselineskip}
\subsection{Positive criteria and their fate}

The following tests are equivalent to ordinary time multiplication under their respective hypotheses, including nonconstant limiting drift where required. Write $K$ for the interpreted numerical field of \cite{kato15} and $Y$ for its definable increasing map from a time tail onto a field tail. In the numerical presentation $Y(t)/X(t)\to1$. Define
\[
T(t)=H^{-1}(H(t-1)+1),\qquad R\in\lbrace T,T^{-1}\rbrace,\qquad X(Rt)=X(t)+|q-p|.
\]
Indeed $X(Tt)=E_p(X(t-1))=X(t)+q-p$, which determines the choice of $R$. Put $I_j(t)=[R^jt,R^{j+1}t]$ for late $t$.

\par\smallskip\noindent\begin{minipage}{\linewidth}\small
\begin{tabularx}{\linewidth}{@{}L{.24}Y@{}}\toprule
\textbf{\color{ink}Source} & \textbf{\color{ink}Witness for ordinary multiplication}\\ \midrule
{\cite{kato13}} & {A definable function $F(t)\to+\infty$ with $F(t+1)-F(t)\to0$}\\ \addlinespace[2pt]
{\cite[Corollary 5]{kato21}} & {A single definable family of field maps containing the germs $Y\circ(t\mapsto \rho t)\circ Y^{-1}$ for infinitely many distinct $\rho\in\mathbb Q_{>0}$}\\ \addlinespace[2pt]
{\cite[Corollary~2.3]{kato26}} & {A definable time set $E$ with both $E$ and its complement unbounded above and $t\in E\iff Rt\in E$ for all sufficiently large $t$}\\ \addlinespace[2pt]
{\cite[Proposition 7]{kato28}} & {A jointly continuous definable family $W_\xi$ from a fixed late time ray to time, indexed by $\xi\in K^k$, and a fixed $\delta>0$ such that for arbitrarily large $n$ one pair $(\xi,t)$ gives $\operatorname{diam}W_\xi(I_j(t))\ge\delta$ for every $0\le j<n$}\\ \addlinespace[2pt]
{\cite{kato31}} & {A definable field-valued sequence with positive-gain blocks of arbitrarily small maximal upward step relative to gain}\\ \addlinespace[2pt]
\bottomrule\end{tabularx}\end{minipage}\par\smallskip

The first criterion is easy to appreciate externally. The ordinary function $\sqrt t$ tends to infinity and its unit increments tend to zero. Writing down this function in real analysis is cheap. Defining its graph from the transition is precisely what the negative theorem precludes.

For the last criterion, write a block as $a_i,\ldots,a_j$ in the ordered field used for measurement. If $a_j>a_i$, consider
\[
\rho(i,j)=\frac{\max_{i\le k<j}(a_{k+1}-a_k)_+}{a_j-a_i}.
\]
A telescoping sum gives $\rho\ge1/(j-i)$. Arithmetic progressions attain this bound. For $a_k=2^k$, the last step alone exceeds half the gain. This illustrates the additional content of the requirement beyond long intervals. The indexing and the field containing the values must be connected by a definable sequence. An arbitrary external assignment of field elements to indices cannot be substituted.

Paper \cite{kato31} proves a uniform positive lower bound within each definable family under the analytic common-ray hypotheses. Under its smooth hypotheses \cite[Theorem~8.6]{kato31} excludes certain continuous algebraic combinations of clock samples by a separate argument. The two results answer different questions about the range of candidate constructions. Together with \cite{kato30}, the equivalences now give nonexistence results for witnesses in their common domain of applicability.

\Needspace{5\baselineskip}
\subsection{From bounded shifts to a negative answer}

The finite-shift family of \cite{kato29} is
\[
(x,u)\longmapsto B^{-1}(B(x)+u),\qquad 0\le u\le1,
\]
on a suitable tail. Adjoining it and restricted analytic functions to the real exponential field gives an exponentially bounded o-minimal structure. Each definable unary function is eventually bounded in absolute value by some fixed iterate of the exponential. The bounded range of $u$ is critical. Iterating an individual shift a fixed number of times does not give a uniform definition for an arbitrary number of iterations.

Building on \cite{MS}, Miller and Starchenko \cite{TG} ask whether every ordered group $(\mathbb R,<,\oplus)$ definable in an o-minimal expansion of the real exponential field is definably isomorphic there to $(\mathbb R,+)$. The negative answer reported in \cite[Theorem~5.3]{kato29} uses a \textbf{different expansion}. It adjoins to the real exponential field the relation of equality of differences of $b(w)=B(w)-B(w_0)$ on a closed tail. This relation defines a continuous group law on the line with no definable isomorphism to addition, even with parameters.

The difference relation defines the graph of $v=b^{-1}(2b(w))$ by $b(v)-b(w)=b(w)-b(w_0)$. For each fixed $n$, once $b(w)>n$ we have
\[
v>b^{-1}(b(w)+n)=E_q^{\circ n}(w).
\]
Since $E_q^{\circ2}(w)>e^w$ eventually, this function outgrows every fixed exponential iterate \cite[Corollary~5.4]{kato29}. This explains why the exponential bound for bounded shifts cannot be applied to the difference structure.

Paper \cite{kato29} draws on Chernikov, Kaplan and Padgett \cite{CKP}, who establish o-minimality of the real field expanded by restricted analytic functions and an analytic Abel coordinate restricted to $[1,\infty)$ for $q\le1$, assuming the equation and positive derivative on $(0,\infty)$. Naming that coordinate makes equality of differences definable. Passing to the smaller language preserves o-minimality but can remove the isomorphism. The exponential bound for finite shifts and the exclusion of a definable isomorphism in the difference language are separate steps in \cite{kato29}. For $q>1$, \cite[Remark 1.3]{CKP} indicates the analogous restriction to $[c_0+1,\infty)$, where $c_0$ is the positive fixed point. The bounded-shift argument of \cite{kato29} treats all real $q$ uniformly.

Here is the strategy of \cite{kato30}. A bound on regular zeros is extended to a smooth conjugacy using finite jets to recover successive exponential scales. A bounded-shift formula places the unit profiles in a single exponentially bounded o-minimal setting. The limiting periodic contribution is separated off, retaining one compact period. The resulting o-minimal reduct and integer data reconstruct the transition expansion. The last step uses the particular control of this reduct. Adjoining the integers to an arbitrary o-minimal expansion would give no such conclusion.

In detail, add all restricted analytic functions on compact boxes and every relation on $\mathbb Z^m$ for all positive $m$. For every definable family of unary sets $D_a$, \cite[Theorem~1.1]{kato30} supplies a finite $r$ uniform in $a$ with
\[
(\partial D_a)^{(r)}=\varnothing,
\]
where a superscript denotes repeated passage to accumulation points. Put $F=\partial D_a$. Each layer $F^{(j)}\setminus F^{(j+1)}$ consists of isolated points of $F^{(j)}$. Thus $D_a$ is its interior together with at most $r$ discrete sets, uniformly in the parameter. This is the unary decomposition required for d-minimality. For related results on sparse expansions see \cite{FM}.

\textbf{Corollary~5.2.} Ordinary multiplication is undefinable even in this expansion.

\textbf{Proof.} The integer predicate is available. With multiplication one could define $\lbrace x:\exists m,n\in\mathbb Z,\ n\ne0,\ nx=m\rbrace$. This is $\mathbb Q$. Its boundary is the whole line and every derived boundary remains the whole line. A definition in the smaller structure would persist in the expansion.~$\square$

This proof pinpoints why \cite{kato15} is consistent with \cite{kato30}. To form the displayed rational set one needs to multiply an integer from the time line by a variable from that same line.

\Needspace{5\baselineskip}
\subsection{Limits of the analytic conclusion}

The quasianalytic estimates of \cite{kato28} control the number of level crossings of nontrivial linear combinations of a fixed number of distinct translates on late unit intervals, even as shifts coalesce. A zero bound for these expressions is weaker than a bound for every first-order family, which may involve quantifiers. Paper \cite{kato30} addresses that larger class.

The standard interpolation problem in \cite[Section 5]{kato27} has an affirmative answer. Set $w_k=X(n_0+k)$ for a sufficiently large integer $n_0$ and let $x$ vary on a compact interval around $[w_0,w_1]$. Then
\[
\Psi_B(w,x)=X(B(w)+B(x)-n_0),\qquad \Psi_B(w_k,x)=E_q^{\circ k}(x).
\]
The shift $B(x)-n_0$ is bounded. Paper \cite[Theorem~5.1]{kato29} proves that the real analytic-exponential structure with this interpolant is o-minimal and exponentially bounded, and that the orbit $\Omega_B=\lbrace w_k:k\ge0\rbrace$ is sparse there. In other words, every definable total real-valued map on a finite Cartesian power of the line sends the corresponding power of $\Omega_B$ to a nowhere dense set. For the distinct unit-profile interpolation problem of \cite[Proposition~2.2]{kato27}, \cite[Appendix A]{kato31} explains how \cite[Theorem~3.1 and Lemma~4.1]{kato30} provide a sparse example.

Paper \cite{kato31} also shows, under its interpolation hypotheses, that bounded errors in composition at the order cuts for each pair force exact composition for all phases on a common tail. This restricts possible interpolants without constructing one with every desired property.

Finally, the change from analytic to smooth coordinates can reverse the answer. Compare the analytic obstruction in \cite[Corollary~8.4]{CKP}. With one analytic coordinate fixed, \cite{kato30} gives a smooth choice jointly definable with it in an o-minimal expansion of the real field, and a different smooth choice whose nonconstant limiting drift is flat at a point and which recovers multiplication. The latter example uses \cite{HW} through \cite{kato11}, as explained in \cite[Remark 5.3]{kato30}. The example in \cite[Proposition~12.3]{kato31} passes the block test through an isolated flat contact. These examples leave room for a finer classification of smooth pairs.

\Needspace{8\baselineskip}
\section{From observing an orbit to generating it}

\Needspace{5\baselineskip}
\subsection{What must remain fixed?}

Unlike the local Nash realization problem in \cite{NP}, the problem studied in \cite{kato32} and \cite{kato33} specifies a single discrete orbit. For this problem, let $T$ be a nonconstant real analytic germ at a fixed point $\alpha$. Assume $x_n\to\alpha$, $x_n\ne\alpha$, and eventually $x_{n+1}=T(x_n)$. Let $\mathbb A$ denote the field of real algebraic numbers and take $k=\mathbb R$ or $k=\mathbb A$. A realization over $k$ consists of an initial state $s_0\in k^D$, an update $R$ and an observation $h$ defined over $k$ with
\[
s_{j+1}=R(s_j),\qquad h(s_j)=x_{n_0+j}\quad(j\ge0).
\]
The permitted operations apply to both maps. The finite transient can be discarded. There is no requirement to infer $s_0$ from the first visible value. This last point allows a realization to store algebraic information invisible in an individual sample.

For example, $x_{n+1}=\sqrt{x_n}$ with algebraic $x_0>1$ converges to one. It has an immediate square-root realization. The fact that each individual $x_n$ is algebraic does little to explain why rational functions with finitely many algebraic constants might fail to suffice. One needs a bound that persists through all time steps.

\Needspace{5\baselineskip}
\subsection{How many coordinates does one orbit require?}

Write $X_j=T^{\circ j}(x)$ for the germ of the $j$th iterate and set
\[
K_n(k)=k(X_0,\ldots,X_n),\qquad
\ell_k=\operatorname{trdeg}_k\bigcup_n K_n(k).
\]
The distinction between $X_j$ and $x_j$ matters. Evaluating the germs along a rational-valued orbit gives only rational numbers, even when the germs are algebraically independent over the reals.

Let $D_k$ be the minimum state dimension for semialgebraic maps over $k$, with value $\infty$ if no finite realization exists. The dimension theorem \cite[Theorem~2.1]{kato32} gives
\[
D_{\mathbb R}=\ell_{\mathbb R},\qquad
D_{\mathbb A}=
\begin{cases}
\ell_{\mathbb A}=\ell_{\mathbb R} & \text{if the tail is algebraic},\\
\infty & \text{otherwise}.
\end{cases}
\]
Here an algebraic tail means that every sufficiently late output is real algebraic. The limit itself may be transcendental.

\textbf{Why a single orbit gives a lower bound.} From a state of dimension $D$, read off $D+1$ consecutive outputs. The image of this semialgebraic map has empty interior in $\mathbb R^{D+1}$ and lies in the zero set of a nonzero polynomial over $k$. The polynomial thus vanishes on every late output window. Substitution of $X_0,\ldots,X_D$ gives an analytic germ with zeros accumulating at $\alpha$, hence the zero germ. Once an iterate is algebraic over its predecessors, composition with $T$ propagates algebraicity to every later step. Thus $\ell_k\le D$.

\textbf{Why the bound is attained.} For $\ell=\ell_k<\infty$, use a window of $\ell$ outputs as the state. The minimal polynomial of $X_\ell$ over $K_{\ell-1}(k)$, after clearing denominators, gives a polynomial in the next output whose coefficients depend on the window. Its leading coefficient and discriminant stay nonzero along the germ on each sufficiently short punctured side of $\alpha$. The desired root therefore has a fixed rank among the real roots on each side. Selecting that rank is semialgebraic. The update discards the oldest output and appends the selected root.

Over $\mathbb A$ the construction must avoid naming a transcendental limit. For $\ell\ge2$ the first two entries suffice. If $T(x)-x$ vanishes to odd order, the sign of their difference distinguishes the sides. At even order the tail is monotone and only one side is needed. For $\ell=1$ an irreducible relation $P(X_0,X_1)=0$ makes $\alpha$ a root of $P(Y,Y)$, which is nonzero since $T$ is not the identity. Finally, on an algebraic tail, relations among any finite list of monomials in the germs can be tested on late windows. Finitely many evaluation rows span the row space, so a nonzero real relation yields one over $\mathbb A$ by row reduction. This explains the equality of transcendence degrees. Without an algebraic tail, even the output requirement fails because semialgebraic maps over $\mathbb A$ preserve algebraic inputs.

\Needspace{5\baselineskip}
\subsection{What local convergence leaves undetermined}

Fix a convergence order $p\ge2$ and a Taylor cutoff $L\ge1$. Paper \cite[Theorem~5.1]{kato32} constructs rational-valued orbits starting at zero with the same limit, the same leading error coefficient one at order $p$, and identical Taylor coefficients of their update germs through degree $L$ at that limit. Their minimum semialgebraic dimensions run through $2,3,\ldots,\infty$. Thus even when the observed rate of convergence is fixed, no finite Taylor cutoff gives a general upper bound on the number of coordinates needed for exact reproduction.

A second distinction appears when the update and readout must be rational functions. For the limit-degree calculation and Section 6.4, assume an algebraic tail and write $K_n=K_n(\mathbb A)$ and $\ell=\ell_{\mathbb A}<\infty$.

After the first dependence the finite extension degrees $[K_{n+1}:K_n]$ are nonincreasing. Indeed, for $\sigma(f)=f\circ T$ we have $K_{n+2}=K_{n+1}\sigma(K_{n+1})$ and $\sigma(K_n)\subset K_{n+1}$. Extending the base can only decrease the degree. The eventual value $d$ is the limit degree of difference algebra \cite{Le}. See \cite{CH} for a related invariant of difference field extensions. With real algebraic outputs, \cite[Theorem~6.1]{kato32} permits any prescribed $d\ge1$ at each finite $\ell\ge2$ while retaining the common local data above.

A rational realization exists exactly when $d=1$ under the finite-dimensional hypothesis \cite[Proposition~7.1]{kato32}, \cite[Theorem~2.2]{kato33}. Indeed, once $K_{n+1}=K_n$, the next output is a rational function of a finite window. The denominator is a nonzero germ and can be avoided by starting sufficiently late.

\textbf{Which bound is sharp?} Write $D^{\mathrm{rat}}_{\mathbb R}$ for the smallest rational state dimension allowing arbitrary real constants, and recall from Section 6.2 that $\ell_{\mathbb R}=D_{\mathbb R}$. For rationally realizable orbits, \cite[Sections 7–8]{kato32} gives
\[
\ell_{\mathbb R}\le D^{\mathrm{rat}}_{\mathbb R}\le \ell_{\mathbb R}+1.
\]
One coordinate suffices when $\ell_{\mathbb R}=1$. For every $\ell_{\mathbb R}\ge2$ the elliptic examples of \cite[Theorem~8.1]{kato32} attain the upper bound over the reals. No two consecutive outputs in those examples are both algebraic \cite[Corollary~8.3]{kato32}. The bound remains valid for algebraic tails, but whether the extra coordinate can be necessary for eventually algebraic or eventually rational outputs is left open in \cite[Question 8.4]{kato32}.

For the square-root example $K_n=\mathbb A(x^{1/2^n})$ on the positive branch. Each extension has degree two because an indeterminate is not a square in its rational function field, as its valuation at zero is odd. Thus $\ell=1$ and $d=2$. One real coordinate suffices, but adding finitely many hidden coordinates cannot rescue rational realization.

\Needspace{5\baselineskip}
\subsection{What the normal closures record}

Choose $F=K_r$ after stabilization, set $E_n=K_{r+n}$ and let $L_n$ be the normal closure of $E_n/F$. Put $G_n=\operatorname{Gal}(L_{n+1}/L_n)$. The key propagation statement of \cite[Proposition~3.1]{kato33} is
\[
G_{n+1}\hookrightarrow G_n^d.
\]
The $d$ copies arise by considering conjugates of the shifted tower over the fixed base. Assuming that $F$ itself is shift-stable would discard the interesting case $d>1$.

Subgroups and finite products preserve the properties of being a 2-group, being solvable, and being a solvable group with prime divisors in a prescribed set $\Pi$. Consequently a kernel with one of these properties forces all later kernels to have it. The realization theorem \cite[Theorem~4.1]{kato33} supplies the much deeper link to operations.

\par\smallskip\noindent\begin{minipage}{\linewidth}\small
\begin{tabularx}{\linewidth}{@{}L{.54}Y@{}}\toprule
\textbf{\color{ink}Allowed operations in addition to field operations} & \textbf{\color{ink}Criterion for some $G_N$, with $\ell<\infty$}\\ \midrule
{Real square roots} & {A 2-group}\\ \addlinespace[2pt]
{Complex radicals} & {Solvable}\\ \addlinespace[2pt]
{Complex roots of prime degrees in $\Pi$} & {Solvable with all prime divisors in $\Pi$}\\ \addlinespace[2pt]
\bottomrule\end{tabularx}\end{minipage}\par\smallskip

For instance, $[L_n:F]=\prod_{j<n}|G_j|$. The odd parts of these degrees are bounded precisely when every sufficiently late kernel is a 2-group. This calculation also explains why a condition on every early kernel would be too strong.

General real radicals require more information. With the stabilized field containing the first two observations, \cite{kato33} uses a finite extension in real Puiseux germs and asks whether shifting it by a period of a recurrent side places it in a real radical tower over that extension. Two cubic examples have identical observation-tree actions but differ in real radical realizability. Thus the tree action alone cannot classify real branches. The paper further relates normalized normal-closure growth to a tree-group dimension and gives a degree-two square-root example attaining half the maximal growth rate.

The comparison with Section 5 is precise at one point. In each case a useful invariant survives a change of representation. To complete recovery one must show that the requisite change of representation is allowed. In Section 5 it is a definable transport of operations. Here it is a compatible choice of real branches through successive updates.

\Needspace{8\baselineskip}
\section{Learning an information cost from constrained choices}

\Needspace{5\baselineskip}
\subsection{A one-dimensional experiment}

The axiomatic study of information costs in rational inattention \cite{CDL} asks what behavior reveals about the cost of information. Here the experiment varies the prior while keeping a single moment constraint fixed. For the axiomatic treatment of inference under linear constraints see Csiszár \cite{Cs}.

Fix $x_1<x_2<x_3$ and $x_1<\mu<x_3$. Let $C_\mu$ be the probability vectors $p$ satisfying $\sum p_i x_i=\mu$. For a strictly positive prior $q$ and a finite convex generator $f$ on $(0,\infty)$, use the convention
\[
D_f(p\Vert q)=\sum_i q_i f(p_i/q_i),\qquad f(1)=0,
\]
with the appropriate endpoint limits. The choice $f(u)=u\log u$ gives relative entropy, denoted by KL. Adding $a(u-1)$ to $f$ changes no divergence between probabilities.

The feasible slice is a segment. Its tangent direction can be written
\[
v=(x_3-x_2,\;x_1-x_3,\;x_2-x_1).
\]
Both $\sum v_i$ and $\sum v_i x_i$ vanish. With a reward vector $r$ the optimization of $D_f(p\Vert q)-r\cdot p$ therefore sees the reward only through $v\cdot r$. Conversely, $v^\perp$ is spanned by the constant vector and the vector of sites. These are exactly the undetectable additive reward changes on this slice.

At an interior optimum for a differentiable generator,
\[
\sum_i v_i f'(p_i/q_i)=v\cdot r.
\]
This single scalar equation explains how varying the prior can probe an entire function. It does not by itself prove identification, especially for nondifferentiable convex costs.

\Needspace{5\baselineskip}
\subsection{The forward calculation and its converse}

\textbf{Proposition~7.1.} There is a unique KL projection of a positive prior onto $C_\mu$. It has coordinates $p_i=q_i e^{\lambda x_i}/Z(\lambda)$, where $Z(\lambda)=\sum_i q_i e^{\lambda x_i}$. Exponentially tilting the prior by any real parameter leaves the projection unchanged.

\textbf{Proof.} The derivative of $\log Z$ is the tilted mean and its second derivative is the strictly positive tilted variance. The mean increases from $x_1$ to $x_3$, so there is a unique parameter giving $\mu$. For the resulting $p$ and every feasible $s$,
\[
D_{\mathrm{KL}}(s\Vert q)-D_{\mathrm{KL}}(p\Vert q)=D_{\mathrm{KL}}(s\Vert p).
\]
Indeed the omitted linear term is $\sum_i(s_i-p_i)(\lambda x_i-\log Z)=0$. Nonnegativity and strictness follow from strict convexity of $u\log u$. A preliminary tilt simply translates the parameter needed to reach the same $p$.~$\square$

The converse in \cite{kato14} uses one fixed triple and one fixed interior mean. If the KL projection minimizes the convex divergence for every positive prior, the divergence is a nonnegative multiple of KL. The minimum need not be strict, which explains the zero multiple. The experiment is small in support size and large in the set of priors tested.

Paper \cite{kato17} reduces the invariance demand in a different direction. A minimizing rule for a finite convex divergence fixes feasible inputs. Invariance under one fixed nonzero exponential tilt at every positive reference forces a nonnegative multiple of KL. Tests initiated only at feasible laws have a different classification involving additive subgroups of tilt parameters and a finite interval test for lattices. One cannot replace ``every positive reference'' by ``every feasible reference'' in the first statement merely by iterating a step.

\Needspace{5\baselineskip}
\subsection{A worked ambiguity}

Take sites $(-1,0,1)$ and $\mu=0$. Write $p=(s,1-2s,s)$ with $0<s<1/2$. Direct differentiation for the objective $\tau D_{\mathrm{KL}}(p\Vert q)-r\cdot p$, $\tau>0$, gives
\[
\log\frac{s^2 q_2^2}{(1-2s)^2 q_1q_3}
=\frac{r_1-2r_2+r_3}{\tau}.
\]
The left side is observable. Even infinitely many priors cannot separate the contrast from the cost scale in this formula. At a fixed prior $q$, adding a known $b\ne0$ to $r_2$ while holding the other rewards fixed changes the numerator on the right by $-2b$. The observed log ratio therefore changes by $-2b/\tau$, so the two measurements identify $\tau$.

Paper \cite{kato16} treats the harder case where the shape of the cost is unknown. Its nonzero-contrast result identifies the KL cost and reward contrast up to a common nonnegative scale (zero allows an identically zero objective) under its choice hypotheses. The paper also classifies a distinct degeneracy for ordinary KL projections. In the example above, add $c\sum_i|p_i-q_i|/2$ to the cost and $c/2$ to the middle reward, with $c\ge0$. Write $s_{\ast}$ for the value of $s$ at the ordinary KL projection. Then
\[
s_{\ast}=\frac{\sqrt{q_1q_3}}{q_2+2\sqrt{q_1q_3}},\qquad
1-2s_{\ast}\ge q_2,\qquad \min(q_1,q_3)\le s_{\ast}\le\max(q_1,q_3).
\]
Indeed, $q_2+2\sqrt{q_1q_3}\le1$ implies both $1-2s_{\ast}\ge q_2$ and $s_{\ast}\ge\min(q_1,q_3)$. The upper bound follows from $2s_{\ast}\le q_1+q_3$. Suppose $q_1\le q_3$. At any feasible $p=(s,1-2s,s)$ the penalty is at least $c(q_3-s)$, with equality at $s_{\ast}$ since only the third component can decrease. Subtracting the bonus $c(1-2s)/2$ gives the lower bound $c(q_3-1/2)$ attained at $s_{\ast}$. Interchanging the outer labels covers the other case. Thus the added term and KL itself are minimized at the same point, so the unique optimizer is unchanged. Under \cite[Theorem 1]{kato16}, such compensation with a nonzero total variation term for every positive prior requires equal spacing and a middle target.

\Needspace{5\baselineskip}
\subsection{Three meanings of an approximate test}

\textbf{Observation error.} Paper \cite{kato18} controls recovery of cost and reward contrast from discrepancies in choice log odds. Its one-sided results have thresholds, and finite designs can give identical choices for distinct costs. The monotone spline analysis quantifies what can still be estimated. To understand the finite-design problem, consider finitely many strictly interior KL solutions. Add to the generator a nonnegative convex hinge $(u-M)_+$ with $M$ larger than all observed likelihood ratios and one. The original fitted points incur zero additional cost and remain optimal. The new generator differs beyond the tested range. This simple construction illustrates the need to specify an estimation interval. The hinge is nonsmooth. Paper \cite[Section 3]{kato18} exhibits the same ambiguity within its smooth class by modifying the derivative outside the tested range.

\textbf{Asymptotic invariance.} In \cite{kato19} the oscillation of fitted log odds over unit intervals is required to vanish uniformly as the tilt goes to minus infinity. Under the stated two-sided curvature bounds the characterization combines agreement with scaled KL up to an affine term above a threshold and regular variation of $\exp(f')$ at zero. A tail experiment sees two regimes of the same generator because some likelihood ratios become small while others remain appreciable. The analysis also treats approximate minimizers.

\textbf{Dynamic feedback.} In \cite[Section 5]{kato20} all immediate rewards are zero. The outer actions terminate and the middle action returns to the calibration state. Denote the reference policy by $q$ as in Section 7.1. If $V_q$ is the value of the state and $\gamma$ the discount factor, the three continuation terms are $(0,\gamma V_q,0)$. Paper \cite{kato20} uses half the contrast of Section 7.3. For an effective reward vector $u$ the two conventions give
\[
K(q)=\frac{u_1+u_3}{2}-u_2=-\gamma V_q,\qquad
u_1-2u_2+u_3=2K(q)=-2\gamma V_q.
\]
Varying $q$ can change $V_q$ and hence the effective contrast, even with the immediate rewards held fixed. At a terminal decision there is no continuation term. Adding $b$ to the middle reward as in Section 7.3 then changes the contrast by $-b$ under the normalization of \cite{kato20}, or by $-2b$ under that of Section 7.3. A separate comparison of cycles and uniform resets \cite[Proposition 5]{kato20} concerns conditioning in the second stage, when rewards are recovered from unconstrained policies.

The three experiments perturb the measurement, the region of the input space, and the decision process respectively. Bounds for one perturbation do not automatically address the other two.

\Needspace{8\baselineskip}
\section{Recovering moments after deletion}

\Needspace{5\baselineskip}
\subsection{A geometric equivalence}

Let $\gamma_m(t)=(t,t^2,\ldots,t^m)$ and let $z$ be a prescribed moment vector. A quadrature rule exact through degree $m$ consists of sites $t_i$ and weights $w_i$ with
\[
\sum_i w_i=1,\qquad \sum_i w_i\gamma_m(t_i)=z.
\]
With nonnegative weights the attainable targets form a convex hull. Requiring strictly positive weights on all survivors and full affine span amounts to requiring ordinary interior membership. To see sufficiency, move an interior point slightly away from the barycenter of the sites, represent the displaced point by nonnegative weights, and mix back a small positive amount of the barycenter.

\textbf{Proposition~8.1 (standard separation argument).} Suppose $0\le r<N$. A point $z$ remains in the convex hull of the survivors of every deletion of at most $r$ of $N$ indexed points if and only if each closed halfspace containing $z$ contains at least $r+1$ of the points.

\textbf{Proof.} If a closed halfspace containing $z$ has at most $r$ points, delete all of them. The survivors lie strictly on its other side. Conversely, strict separation of $z$ from any surviving finite hull supplies a closed halfspace containing $z$ and only deleted points.~$\square$

This gives an immediate operational meaning to empirical halfspace depth. It also explains why boundary conventions must accompany an exact count. For a depth version of Carathéodory's theorem see \cite{FH}.

\Needspace{5\baselineskip}
\subsection{Three choices of what is prescribed}

In \cite{kato6} the parameter on $[-1,1]$ has the uniform probability law. Its image under the moment curve has a unique deepest point in every dimension. Exact maximal depths are given through dimension seven, with computer-assisted interval proofs in dimensions four through seven. For $m=1$ the result reduces to uniqueness of the median. In higher dimensions a linear functional of $\gamma_m(t)$ is a polynomial, so the mass cut out by a halfspace becomes the length of a polynomial sign set under the uniform law.

\Needspace{10\baselineskip}
In \cite{kato7} the target is an arbitrary interior moment vector on an open interval, and the sites can be designed. For $r\ge1$ the sharp counts are

\par\smallskip\noindent\begin{minipage}{\linewidth}\small
\begin{tabularx}{\linewidth}{@{}L{.14}RR@{}}\toprule
\textbf{\color{ink}Degree} & \textbf{\color{ink}Positive weights on all survivors and full span} & \textbf{\color{ink}Zero weights allowed}\\ \midrule
{$2k-1$} & {$(k+1)(r+1)$} & {$(k+1)(r+1)-1$}\\ \addlinespace[2pt]
{$2k$} & {$(k+1)(r+1)+1$} & {$(k+1)(r+1)$}\\ \addlinespace[2pt]
\bottomrule\end{tabularx}\end{minipage}\par\smallskip

The restriction $r\ge1$ matters. Even without deletions, full affine span in dimension $m$ requires at least $m+1$ sites, which the strict column would not always supply at $r=0$.

For example, in degree two with one deletion, four sites suffice for the relaxed task and five are necessary and sufficient for the strict task. The even-degree minimum in the relaxed setting decomposes into $r+1$ disjoint positive rules of $k+1$ nodes each. Having one intact rule after $r$ deletions explains sufficiency. Necessity of that decomposition is the substantive converse in \cite{kato7}.

In \cite{kato9} the sites are equally spaced. Uniformly for $m,r\ge1$ the cost for an optimally chosen target has order $\Theta(mr)$, while retaining the original empirical mean of the moment vectors costs $\Theta(m^2r)$. The extra factor of $m$ arises within the grid problem when the target is fixed at the pre-deletion empirical mean. It cannot be inferred merely by comparing an unrestricted quadrature rule with a grid.

\Needspace{5\baselineskip}
\subsection{What is actually recovered?}

Many measures have the same truncated moment vector. A successful deletion-robust rule preserves the integral of every polynomial through a given degree. It need not approximate the deleted weights, much less identify the generating measure. In the language of Proposition~2.1 the recovered quantity is a linear functional on a finite-dimensional test space. Changing the space changes the relevant fibers.

This perspective also distinguishes existence of positive weights from a useful lower bound on their sizes. In the regular half-angle designs studied in \cite{kato7}, reoptimization at the minimum even count can improve exponential decay of the smallest weight to polynomial decay without moving the sites. The placement and the numerical usefulness of the weights are separate design decisions.

\Needspace{8\baselineskip}
\section{Periods, frequencies and observation windows}

\Needspace{5\baselineskip}
\subsection{One window or a window at every phase?}

For a continuous nonconstant periodic signal $s$ on the line its period group is $P(s)=\lbrace h:s(t+h)=s(t)\ \text{for every }t\rbrace$. In \cite{kato10} each moving window is observed through a complete invariant for the action $y_j\mapsto e^{Q(j)}y_j$, where $\deg Q\le m$. Thus two windows have the same observation precisely when related by such a rescaling. Under the signal assumptions, including a zero set with empty interior, two incommensurable steps with $m+2$ samples each recover the period group from windows at all phases. The sample count is per step and per phase.

The elementary reason to try two steps is that a continuous function invariant under two nonzero translations of irrational ratio is constant. Integer combinations of the two translations are dense, and continuity extends invariance to the closure. The actual recovery theorem must first obtain the relevant invariances from distorted windows. The density argument alone does not remove the distortion.

In \cite{kato12} there is a single consecutive window. A sinusoid is added to an unknown polynomial trend of degree at most $m$. In the nonaliased frequency range and nonzero-amplitude setting the sharp uniform length is $m+5$. The phase quantifier is responsible for an extra sample.

\Needspace{5\baselineskip}
\subsection{A short proof of the window threshold}

Take $y_j=P(j)+a\cos(\omega j+\phi)$, $a\ne0$, $0<\omega<\pi$. Apply the forward difference $\Delta^{m+1}$ to the data. It annihilates $P$ and multiplies the complex sinusoid by $(e^{i\omega}-1)^{m+1}\ne0$. Thus the remaining sequence $z$ is a nonzero sinusoid satisfying
\[
z_{j+2}+z_j=2\cos(\omega)z_{j+1}.
\]
With four consecutive values at least one of the two interior values is nonzero, since consecutive zeros would force the whole sequence to vanish. One recurrence then yields $\cos\omega$, hence $\omega$. Four differences require $m+5$ original samples.

For sharpness, with only three remaining values the triple $(1,0,-1)$ is possible at every frequency in the range. Indeed $-\sin(\omega(j-1))/\sin\omega$ realizes it. Each such sinusoid is the difference of order $m+1$ of another sinusoid at the same frequency. Fix one original sample vector giving that triple. The difference between this vector and any of the other preimages lies in the kernel of $\Delta^{m+1}$, hence is the restriction of a polynomial of degree at most $m$ by finite interpolation. Adjusting the trend therefore makes all these frequencies indistinguishable.~$\square$

The proof exhibits an exact obstruction at the shorter length. At the sufficient length it still divides by a potentially small number. Paper \cite[Theorem 4]{kato12} studies the limiting minimax error under vanishing bounded noise with an amplitude floor, a fixed band $[\beta,\pi-\beta]$ for $0<\beta<\pi/2$, and a prescribed limiting ratio $(m+1)/n$ for $n$ samples. Exact solvability does not determine that limit.

\Needspace{5\baselineskip}
\subsection{A common calculation with three-point choice}

The contrast in Section 7 for equally spaced sites is proportional to $(1,-2,1)$. This is exactly the second-difference filter. In one problem the nuisance is an affine reward on the support. In the other it is an affine trend in sample time when $m=1$. The linear calculation is identical, but the remaining equations differ. One identifies a reward-to-cost ratio, the other a recurrence coefficient. This small overlap gives a concrete example of a reusable proof step across the survey.

\Needspace{5\baselineskip}
\subsection{How much does a missing observation cost?}

The count $m+5$ in Section 9.2 concerns consecutive observations. Losing even one interior sample can invalidate several consecutive differences. Suppose that the surviving indices are known, that at most $r$ samples may be erased anywhere in a window of length $N$, and that the trend is still an arbitrary polynomial of degree at most $m$.

For a pair of signals with distinct frequencies, let $E$ be the sites where they differ. They can give the same surviving record precisely when $|E|\le r$. This is the minimum-distance viewpoint familiar from sparse interpolation \cite{KP} and \cite{KY}. It concerns an arbitrary pattern of erasures, whereas \cite{Ta} studies random subsampling with spectral separation.

A simple example explains why counting the surviving sites is insufficient. By the fifth-root identity, $1+2\cos(2\pi j/5)$ and $-2\cos(4\pi j/5)$ agree off the multiples of five. In the window $1,\ldots,5r+4$, erasing just those multiples hides every disagreement. For constant trends, $5(r+1)$ sites suffice because one of $r+1$ disjoint blocks of five survives intact.

Consecutive blocks also appear in the sparse interpolation method of Comer, Kaltofen and Pernet \cite{CoKP}. Under their roots-of-unity and divisibility hypotheses, Kaltofen and Pernet \cite[Theorem 3]{KP} combine a periodic example with a block argument to compute a minimum distance. For constant trends the signal difference here has at most five unit-circle modes. As explained in \cite[Section 1.1]{kato34}, the sufficiency of $5(r+1)$ sites also follows by taking five modes in \cite[Theorem O, p. 30]{EN}.

Let $N_m(r)$ be the least sufficient window length, counting the erased sites. Papers \cite{kato12} and \cite[Theorems 1.2–1.3]{kato34} give
\[
N_m(0)=m+5,\qquad N_m(1)=10+2\lfloor m/2\rfloor.
\]
A single known erasure therefore costs five extra sites for even $m$ and four for odd $m$. For a quartic trend, nine consecutive samples suffice. On thirteen sites the loss of the central value can leave two frequencies consistent with all twelve surviving observations. Their cosines are $(-1\pm\sqrt{3/5})/2$ \cite[Section 4.3]{kato34}. Fourteen sites guarantee identification wherever the loss occurs.

\textbf{Why parity enters.} Let $S$ be the forward shift. Apply the filter
\[
D(S)=\prod_{\theta\in\lbrace \omega,\omega'\rbrace}(S^2-2\cos(\theta)S+1)
\]
to the difference $f$ of two competing signals. It removes both sinusoids and leaves a polynomial $Q$ of degree at most $m$. If the trend difference is nonzero, its degree is preserved because $D(1)>0$. Each run of five zeros of $f$ gives a root of $Q$ at the start of that window.

Suppose the signals disagree at just one of $m+9$ sites. The other $m+8$ sites form at most two runs of zeros of $f$, so one run has length at least four. If $Q$ vanished identically, the recurrence $D(S)f=0$ would propagate those four zeros in both directions, contradicting the discrepancy.

Of the $m+5$ filter outputs, only windows containing the discrepancy can give nonzero values. There are at most five such windows, so $Q$ has at least $m$ distinct roots among the window starts. Since $Q$ is nonzero of degree at most $m$, it has exactly $m$ such roots. All five windows containing the discrepancy must therefore lie inside the observation interval and give nonzero outputs. Let $l$ and $h$ count the roots to the left and right of this block, respectively. The two outer outputs are equal because the end coefficients of $D$ are both one. Factoring $Q$ at the consecutive roots on either side gives their right-to-left ratio as
\[
\binom{l+4}{4}\bigg/\binom{h+4}{4}=1.
\]
Since $\binom{k+4}{4}$ increases strictly with $k\ge0$, we get $l=h$. Thus $m=l+h$ is even and the erasure is central. Paper \cite[Section 4]{kato34} constructs the corresponding frequency pair for every even degree. For odd $m$, the construction for $m-1$ gives ambiguity on one fewer site.

\textbf{Several erasures.} For $r\ge2$, put $\delta_{m,r}=1$ if $m$ and $r$ have the same parity and $\delta_{m,r}=0$ otherwise. With $x_+=\max(x,0)$, \cite[Theorem~1.2]{kato34} gives
\[
\max\lbrace 5(r+1),m+9+r\rbrace\le N_m(r)
\le 5(r+1)+\min\lbrace m,(2m-2-r-\delta_{m,r})_+\rbrace.
\]
The first lower bound comes from the period-five example. For even degrees, the second follows by appending erased sites to the one-erasure construction. For odd degrees, \cite[Section 5]{kato34} uses two discrepancies of opposite sign. On the upper-bound side, overlapping five-sample windows restrict how many discrepancies can lie close together. Isolated discrepancies impose additional symmetry conditions on $Q$ that force zeros of its third derivative when its degree is at least three.

The lower bound is exact in the following ranges by the analytic estimates and computer-assisted proof in \cite[Proposition~6.1]{kato34}.

\par\smallskip\noindent\begin{minipage}{\linewidth}\small
\begin{tabularx}{\linewidth}{@{}L{.46}Y@{}}\toprule
\textbf{\color{ink}Number of known erasures} & \textbf{\color{ink}Degrees covered by Proposition~6.1}\\ \midrule
{$r=2$} & {$0\le m\le12$}\\ \addlinespace[2pt]
{$r=3$} & {$0\le m\le9$}\\ \addlinespace[2pt]
{$r\ge4$} & {$0\le m\le7$}\\ \addlinespace[2pt]
\bottomrule\end{tabularx}\end{minipage}\par\smallskip

For example, $N_4(0)=9$, $N_4(1)=14$ and $N_4(2)=15$. The second erasure adds just one site to the required window length. The general bounds also determine the answer for every fixed degree once $r$ is large enough. If up to $t$ additional surviving observations can be corrupted at unknown sites, the exact threshold becomes $N_m(r+2t)$ \cite[Corollary~5.3]{kato34}. Two candidate explanations may each assign errors to a different set of $t$ sites.

The comparison with Section 8 turns on what may change after deletion. Quadrature permits a new choice of weights on the survivors. Frequency identification asks whether every competing frequency is still excluded by the surviving equations.

\Needspace{8\baselineskip}
\section{Synthesis and further questions}

\Needspace{5\baselineskip}
\subsection{A calculus of contrasts}

One connection among the examples admits a general formulation. Let $V$ be a finite-dimensional Euclidean space of observations, $U$ a subspace of unrestricted nuisance terms, and $s:\Theta\to V$ a model. Let $L:V\to W$ be linear with kernel $U$. The observed vector is $s(\theta)+u$, with $u\in U$.

\textbf{Proposition~10.1.} A target $q(\theta)$ is identifiable exactly when it is constant on the fibers of $Ls$. In Euclidean norm the smallest possible distance between observations from $\theta$ and $\theta'$ equals
\[
\|P_{U^\perp}(s(\theta)-s(\theta'))\|.
\]
\textbf{Proof.} Two observation sets intersect precisely when the two signals differ by an element of $U$. They then coincide as affine spaces. Minimizing the distance amounts to subtracting the orthogonal projection of the difference onto $U$.~$\square$

Consequently observations with adversarial error at most $\varepsilon$ can coincide for two parameter values precisely when the displayed distance is at most $2\varepsilon$. For sufficiency take the midpoint of a closest pair. For necessity use the triangle inequality. This statement applies before any choice of numerical estimator.

The projection formula clarifies why two filters with the same kernel can be equally good for exact recovery and differently conditioned in their output norms. For a prescribed grid of distinct points $t_i$, the polynomial nuisance matrix has entries $t_i^j$. Its transpose sends quadrature weights to moments. Thus a contrast annihilating polynomial trends is a signed perturbation of weights preserving those moments. Positivity then determines which perturbations are feasible. This is a direct linear-algebraic connection between Sections 8 and 9.

For example, at sites $0,1,2$ all probability weights with mean one have the form $(s,1-2s,s)$, $0\le s\le1/2$. The same vector $(1,-2,1)$ generates the tangent space of this family, tests a reward for affine dependence and annihilates a linear trend. At the endpoints of the segment some weights vanish. Requiring strict positivity removes exactly those endpoints. This one experiment contains the distinction between moment constraints, observable contrasts and support restrictions.

\Needspace{5\baselineskip}
\subsection{Where the analogy ends}

The quotient calculation works because every nuisance term in a linear space is permitted. Analytic reparametrizations must respect composition and domain restrictions. Radical realizations must respect order and branch choices. A definable witness must come from a formula of finite length. None of these conditions follows from a small fiber or from a vector-space decomposition.

For example, in the pure ordered additive group each fixed rational dilation is definable by repeated addition. A single definable family realizing all these slopes would have to overcome the finiteness of slopes in a semilinear family. Section 5.3 asks a related uniformity question after transporting the dilations into the interpreted field.

\Needspace{5\baselineskip}
\subsection{Questions suggested by the comparison}

The following questions are proposed here as research directions. Their priority in the wider literature has not been assessed.

\begin{enumerate}
\item \textbf{Intermediate regularity.} Which derivative bounds on both Abel coordinates suffice for the uniform boundary conclusion of \cite{kato30}? A useful first test would isolate the step that requires analytic continuation after the translate estimates of \cite{kato28} are available. The analytic case and the unrestricted smooth counterexamples are already separated.
\item \textbf{Rational state dimension.} For which $\ell\ge2$ can an orbit with an algebraic tail have semialgebraic dimension $\ell$ but require $\ell+1$ rational coordinates over the reals? Can the same happen for a rational tail \cite[Question 8.4]{kato32}?
\item \textbf{Language size.} Between separately named graphs and a variable base, what restrictions on the set of admissible bases still allow parameter-free recovery of successor? One concrete experiment is a single ternary predicate restricted to a prescribed convergent sequence of bases and its limit, with no ambient arithmetic. The ability to quantify over this sequence distinguishes the experiment from \cite{kato24}.
\item \textbf{Real branches.} Which finite extra data on an observation tree distinguish the two cubic models in \cite{kato33} and extend to a sufficient criterion in a larger class? The real Puiseux criterion gives a standard against which any proposed finite invariant can be tested.
\item \textbf{Design with missing observations.} Does $N_m(r)=\max\lbrace 5(r+1),m+9+r\rbrace$ hold for all $r\ge2$ beyond the ranges established in \cite{kato34}? An affirmative answer would give $R(m)=1+\lceil m/4\rceil$ for $m\ge2$, where $R(m)$ is the least integer such that $N_m(r)=5(r+1)$ for all $r\ge R(m)$. For now \cite[Corollary~5.2]{kato34} gives this expression as a lower bound and gives upper bounds $2m-2$ for even $m$ and $2m-3$ for odd $m$. What changes on a frequency band bounded away from zero and $\pi$?
\item \textbf{Calibration under feedback.} The continuation lemma of \cite{kato20} covers terminal decisions, no return with an unchanged downstream problem, and changes of continuation values affine in the action statistic. More generally, suppose only the calibration state is perturbed. If for every state that can reach it the one-step probability of entering that state from the calibration state is affine in the action statistic, the continuation contrast cannot change. Indeed the contrast kills each such probability vector, and all other states have unchanged values. When is this condition necessary for invariance across all reference policies and cost scales?
\end{enumerate}

\Needspace{10\baselineskip}
\subsection{Conclusion}

The opening table asked how to return from a relative quantity to its underlying operation. In its simplest form this amounts to supplying an origin. For Abel transitions the missing information can be an entire identification between two real lines. For an analytic orbit, a finite Taylor expansion can leave the required state dimension undetermined. Even after that dimension is known, the permitted operations decide whether the next output can be generated. In the three-point experiment the missing scalar can be supplied by a controlled change in reward. For a sinusoid with a polynomial trend, one additional consecutive sample removes a phase ambiguity. If identification must survive any single erasure whose location is reported, the required window grows by five sites for even trend degrees and four for odd degrees.

A useful reconstruction statement therefore specifies three things together — the observations, the object to be recovered, and the operations allowed in the recovery. In each of the examples the sharpest distinction becomes visible when one of these is varied and the other two are held fixed.

\phantomsection\addcontentsline{toc}{section}{Reading guide}
\section*{Reading guide}

\par\smallskip\noindent\begin{minipage}{\linewidth}\small
\begin{tabularx}{\linewidth}{@{}L{.43}L{.12}Y@{}}\toprule
\textbf{\color{ink}Starting question} & \textbf{\color{ink}Sections} & \textbf{\color{ink}Surveyed papers}\\ \midrule
{Which iteration data define arithmetic?} & {2–3} & {\cite{kato1}, \cite{kato5}, \cite{kato8}, \cite{kato22}, \cite{kato23}, \cite{kato24}, \cite{kato25}}\\ \addlinespace[2pt]
{What selects a continuous interpolation or a forecast family?} & {4} & {\cite{kato1}, \cite{kato2}, \cite{kato3}, \cite{kato4}}\\ \addlinespace[2pt]
{Which field can a change of coordinates recover?} & {5} & {\cite{kato11}, \cite{kato13}, \cite{kato15}, \cite{kato21}, \cite{kato26}, \cite{kato27}, \cite{kato28}, \cite{kato29}, \cite{kato30}, \cite{kato31}}\\ \addlinespace[2pt]
{How many coordinates suffice to reproduce an orbit?} & {6.1–6.3} & {\cite{kato32}}\\ \addlinespace[2pt]
{Which operations can generate the next output?} & {6.3–6.4} & {\cite{kato32}, \cite{kato33}}\\ \addlinespace[2pt]
{What does constrained choice identify?} & {7} & {\cite{kato14}, \cite{kato16}, \cite{kato17}, \cite{kato18}, \cite{kato19}, \cite{kato20}}\\ \addlinespace[2pt]
{How many sites survive deletion?} & {8} & {\cite{kato6}, \cite{kato7}, \cite{kato9}}\\ \addlinespace[2pt]
{How do moving windows reveal periods?} & {9.1} & {\cite{kato10}}\\ \addlinespace[2pt]
{How many sites identify a frequency with or without erasures?} & {9.1–9.4} & {\cite{kato12}, \cite{kato34}}\\ \addlinespace[2pt]
\bottomrule\end{tabularx}\end{minipage}\par\smallskip

\phantomsection\addcontentsline{toc}{section}{AI assistance}
\section*{AI assistance}

OpenAI ChatGPT (GPT-6.3 Astra), including Codex, was used to organize the survey, compare source materials, develop illustrative arguments and questions, draft and revise the text, prepare the TeX source and PDF, and check the bibliography against the available records. Anthropic Claude Opus 5.6 and Google Gemini 3.1 Pro provided review comments and checked the formatting. The erasure problem arose during preparation of this survey. Claude suggested the period-five example and the count of empty windows during review. Paper \cite{kato34} gives the full proofs and describes the contributions to that investigation. The disclosures in the individual papers concern their respective research and preparation.

\clearpage
\phantomsection
\end{document}